\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=28mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{123E46}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,citecolor=link,linkcolor=link,
 pdftitle={Optimal storage and index coding on odd folded cubes},
 pdfauthor={William Bergamo},
 pdfsubject={An entropy upper bound for locally recoverable codes},
 pdfkeywords={folded cubes, storage codes, index coding, polymatroids}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\ones}{\mathbf 1}
\newcommand{\given}{\mid}
\newcommand{\I}{\mathrm I}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\field}[1]{\textbf{\color{ink}#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\linespread{1.02}\selectfont
\begin{center}
  {\small\sffamily\color{link} ASTRA PAPERS \quad / \quad 001 \quad / \quad RESEARCH DRAFT\par}
  \vspace{4mm}
  {\LARGE\bfseries\color{ink} Optimal storage and index coding\\[3pt] on odd folded cubes\par}
  \vspace{3mm}
  {\large William Bergamo\par}
  {\small\itshape Independent Researcher\par}
  \vspace{2mm}
  {\small 15 December 2026\par}
\end{center}
\begin{abstract}
On the folded $(2k+1)$-cube with $N=4^k$ vertices, a code in which
each symbol is recoverable from its neighbors stores at most
$(N+\sqrt N)/2$ symbols. The proof groups vertices by the signs of
paired coordinates and applies a recursive inequality for submodular
functions. The bound matches a known binary construction even when
nonlinear recovery is allowed. The minimum binary broadcast length
for zero-error index coding is $(N-\sqrt N)/2$ bits. On the folded
7-cube these optima are 36 stored bits and 28 broadcast bits.
\end{abstract}

\section{The coding problems}
For $k\ge 1$, let $F_{2k+1}$ be the graph obtained by identifying
antipodal vertices of the $(2k+1)$-dimensional cube. Write $W$ for
its vertex set and $\Gamma(v)$ for the neighbors of $v$. Each vertex
carries one symbol from the same alphabet $Q$, with $|Q|=q\ge2$.

A \emph{storage code} is a nonempty set $C\subseteq Q^W$ such that
two codewords agreeing on $\Gamma(v)$ agree at $v$, for every $v$.
It stores $\log_q |C|$ symbols. In \emph{index coding}, every input
$x\in Q^W$ is possible. A sender broadcasts $L(x)$ to all vertices.
Receiver $v$ must determine $x_v$ from the broadcast and
$x_{\Gamma(v)}$ for every input. The cost is $\log_q|\operatorname{im} L|$.
These are standard graph coding problems \cite{AK}.

\begin{theorem}\label{thm:main}
For every $k\ge1$ and every finite alphabet as above,
\[
 \log_q |C| \le \frac{4^k+2^k}{2}
 \qquad\text{and}\qquad
 \log_q|\operatorname{im} L| \ge \frac{4^k-2^k}{2}.
\]
Both bounds are attained for $q=2$ and hence for binary blocks.
\end{theorem}

The binary construction and its dimension are known \cite{BZ,BSY}.
The contribution here is a matching upper bound for arbitrary recovery
functions. Theorem~\ref{thm:rank} proves a more general inequality.
Section~\ref{sec:context} compares it with earlier bounds.

\subsection*{Methodology and AI assistance}
\noindent\field{Research direction}
William Bergamo initiated and directed the investigation. He designed
and refined the prompts, monitored progress, and redirected the search
when the AI repeated unsuccessful approaches. He requested a broader
literature review to distinguish the general bound from the known
construction and earlier special cases.

\noindent\field{AI assistance}
OpenAI Astra (\code{gpt-6.3-astra}, accessed through Codex) developed
the mathematical argument, searched the literature, drafted the
manuscript, and wrote the Lean proofs and Python checks.
Section~\ref{sec:context} describes what these checks establish.

\newpage
\linespread{1.15}\selectfont
\section{A recursive inequality for local recovery}
\subsection{Coordinates and information}
Choose the representative ending in zero from each antipodal pair.
Deleting its last bit identifies $W$ with $\F^{2k}$. Flipping a bit
of the original cube either flips one retained bit or, for the last
bit, requires complementing all retained bits to return to our chosen
representatives. The edge differences are therefore $e_1,\ldots,e_{2k}$
and the all-ones vector $\ones$.

We will also use coordinates in which neighbors agree in at most one
bit. The change of labels is
\[
  T(x)=x+\left(\sum_{i=1}^{2k}x_i\right)\ones \qquad\text{over }\F .
\]
Since $\ones$ has even weight, $T$ preserves parity and $T^2$ is the
identity. Linearity sends the edge differences to $\ones+e_i$ and
$\ones$. These are exactly the differences of weight $2k-1$ or $2k$.

\medskip
\noindent\field{Information functions}
Let $h$ be a real-valued, monotone, submodular function on subsets of a
finite ground set, with $h(\varnothing)=0$. Write commas for unions and
put
\[
 h(A\given B)=h(A,B)-h(B),\qquad
 \I(A;B\given D)=h(A\given D)-h(A\given B,D).
\]
We omit empty conditioning sets. Submodularity makes $\I$ nonnegative,
and expanding it shows symmetry in $A,B$. In particular conditioning can
only decrease $h(A\given D)$. Both $h$ and $\I$ obey the chain rule by
telescoping. The function $A\mapsto h(A\given D)$ again satisfies all
three hypotheses.

\subsection{An inequality with a recovery term}
Let $G$ have finite vertex set $S$ and neighborhoods $N_G(i)$. Attach a
block $X_i$ of ground elements to each vertex, allowing overlap. Write
$X_D=\bigcup_{i\in D} X_i$. Define the residual at $i$ by
$d_G(i)=h(X_i\given X_{N_G(i)})$. Consider the property that for all such
functions and blocks,
\begin{equation}\label{eq:half}
 2h(X_S)\ \le\ \sum_{i\in S}\bigl(h(X_i)+d_G(i)\bigr).
\end{equation}
When each block is determined by its neighbors, the residuals vanish.
Keeping them in the inequality lets us apply it to a smaller graph even
when its vertices need information from outside that graph.

The graph with no vertices satisfies \eqref{eq:half}. Deleting edges
preserves the property because each residual can only increase.
Conditioning every term on a fixed block is also valid, by applying the
property to the conditioned function. We next show how to generate a
family of graphs satisfying \eqref{eq:half}.

\medskip
\noindent\field{How this will be used}
The relabeled vertices will be grouped into blocks indexed by words
over three signs. One exceptional block, of size $2^k$, will be given
as side information. On the other blocks \eqref{eq:half} will charge
at most half a symbol per vertex. This accounts for the two terms
in the storage bound.

\newpage
\subsection{The extension step}
From $G$ form a graph with vertices $U_i,V_i,R_i$ for $i\in S$, and
two more vertices $U_*,V_*$. Write $U,V$ for the two full sides,
including the starred vertices, and $R$ for the third layer.
Connect $U_*$ to every vertex in $V$ and $V_*$ to every vertex in $U$.
Join $U_i$ to $V_j$ when $j\in N_G(i)$. Put a copy of $G$ on $R$ and
join each $R_i$ to $U_i$ and $V_i$. These are all the edges.

\begin{lemma}\label{lem:extend}
If $G$ satisfies \eqref{eq:half}, then so does its extension.
\end{lemma}
\begin{proof}
Identify vertices with their blocks. Write $d$ for residuals in the
extension. Set $J_i^V=\{V_*\}\cup\{V_j:j\in N_G(i)\}$ and define
$J_i^U$ symmetrically. Apply \eqref{eq:half} to the blocks $U_i$
indexed by $G$, conditioning on $V,U_*$. The chain rule gives
\begin{equation}\label{eq:side}
 2h(U\given V)\le 2d(U_*)+
 \sum_i\bigl(h(U_i\given V,U_*)+h(U_i\given V,J_i^U)\bigr).
\end{equation}
There is a second inequality with $U,V$ exchanged. To control the sums,
expand $\I(R_i;U,V)$ by revealing $J_i^V,U_i,U,V_i,V$ in order.
Retain the second and fourth increments, which gives
\begin{align}
 \I(R_i;U,V)
 &\ge \I(R_i;U_i\given J_i^V)+\I(R_i;V_i\given U,J_i^V) \notag\\
 &\ge h(U_i\given V,U_*)+h(V_i\given U,J_i^V)
        -d(U_i)-d(V_i). \label{eq:couple}
\end{align}
Indeed $J_i^V\subseteq V$, and $h(U_i\given J_i^V,R_i)=d(U_i)$.
Also $h(V_i\given U,J_i^V,R_i)\le d(V_i)$ since $U$ contains $J_i^U$.
These observations give the second line by symmetry of $\I$.

Add \eqref{eq:couple} to its exchanged version. The four positive
terms are exactly the four summands at $i$ in the two versions of
\eqref{eq:side}. Summing over $i$ and dividing by two yields
\begin{equation}\label{eq:twosides}
 h(U\given V)+h(V\given U)\le
 \sum_{p\in U\cup V}d(p)+\sum_i\I(R_i;U,V).
\end{equation}
Apply \eqref{eq:half} to $R$ given $U,V$. Every $R_i$ has all its
external neighbors in the conditioning set, so
\[
 2h(R\given U,V)\le\sum_i\bigl(h(R_i\given U,V)+d(R_i)\bigr).
\]
Add this inequality to \eqref{eq:twosides} and use
$\I(R_i;U,V)+h(R_i\given U,V)=h(R_i)$. Finally add
$h(U)+h(V)\le\sum_{p\in U\cup V}h(p)$, observing that
\[
 h(U)+h(V)+h(U\given V)+h(V\given U)=2h(U,V).
\]
The resulting left side is $2h(U,V,R)$, as required.
\end{proof}

\newpage
\section{Grouping the cube by signs}
\begin{lemma}\label{lem:signed}
For each $s\ge 0$, let $G_s$ have all nonzero words of
$\{-1,0,1\}^s$ as vertices. Join $a,b$ if $\|a+b\|_1\le 1$.
Then $G_s$ satisfies \eqref{eq:half}.
\end{lemma}
\begin{proof}
The graph $G_0$ is empty. Given $G_{s-1}$, label the vertices of
its extension by
\[
 U_i=(1,i),\quad V_i=(-1,i),\quad R_i=(0,-i),
 \qquad U_*=(1,0),\quad V_*=(-1,0),
\]
where $i$ ranges over the nonzero suffixes. Two words in $U$, or
two in $V$, contribute 2 at the first coordinate alone. Between
$U$ and $V$ the suffixes decide adjacency, and a zero suffix is
covered by a starred vertex. Inside $R$ the test is that of $G_{s-1}$.
Between $R$ and either other layer the first coordinate uses the
entire allowance of 1, so the suffixes must cancel. Hence every edge
of $G_s$ occurs in the extension. Apply Lemma~\ref{lem:extend} and
delete any extra edges.
\end{proof}

\begin{theorem}[Recoverable information]\label{thm:rank}
Let $h$ be as in Section 2 on the vertices $W$ of $F_{2k+1}$.
If $h(\{v\})\le1$ and $h(\{v\}\given\Gamma(v))=0$ at every vertex,
then $2h(W)\le 4^k+2^k$.
\end{theorem}
\begin{proof}
Use the labels given by $T$. Group the $2k$ bits into consecutive
pairs. For a pair $(a,b)$ use its integer sign $\sigma(a,b)=a+b-1$.
Thus the label $\lambda(x)$ of a vertex is a word of $k$ signs.
\[
\begin{array}{c|cccc}
\text{pair}&00&01&10&11\\ \hline
\sigma&-1&0&0&1
\end{array}
\qquad
\begin{aligned}
|\sigma(a,b)+\sigma(c,d)|
&\le |a+c-1|+|b+d-1|\\
&=\mathbf 1_{a=c}+\mathbf 1_{b=d}.
\end{aligned}
\]
Summing over pairs shows that adjacent $x,y$ satisfy
$\|\lambda(x)+\lambda(y)\|_1\le1$. In particular two vertices with
the same nonzero label cannot be neighbors.

Let $B=\lambda^{-1}(0)$ and $X_i=\lambda^{-1}(i)$ for $i\ne0$.
There are two mixed pairs at each position, so $|B|=2^k$. For
$v\in X_i$, all its neighbors lie in $B\cup X_{N_{G_k}(i)}$.
By diminishing returns, conditioning on this union leaves zero
residual at $v$. Exposing the vertices of $X_i$ one by one leaves
zero residual for the whole block, by the chain rule.

Apply Lemma~\ref{lem:signed} to $G_k$ with $h$ conditioned on $B$.
Subadditivity and the singleton bounds give
\[
  2h(W\given B)\le \sum_{i\ne0} h(X_i\given B)
       \le \sum_{i\ne0}|X_i|=4^k-2^k.
\]
Adding $2h(B)\le 2\cdot 2^k$ proves the assertion.
\end{proof}

\begin{corollary}[Unequal capacities]\label{cor:unequal}
Assume local recovery but drop the singleton bounds. Then
$2h(W)\le (1+2^{-k})\sum_{v\in W} h(\{v\})$.
\end{corollary}
\begin{proof}
Average $h$ over all translations of the cube. Translations preserve
adjacency, so the average still has local recovery. It has total value
$h(W)$ and constant singleton value $c=4^{-k}\sum_v h(\{v\})$.
For $c>0$ divide by $c$ and apply Theorem~\ref{thm:rank}. If $c=0$,
subadditivity gives $h(W)=0$.
\end{proof}

\newpage
\section{From the inequality to optimal codes}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $X$ uniformly from $C$. For $D\subseteq W$ put
$h(D)=H_q(X_D)$, the Shannon entropy of the coordinates in $D$ with
logarithms to base $q$. This function is normalized, monotone and
submodular, with singleton values at most one. Local recovery gives
$h(\{v\}\given\Gamma(v))=0$. Thus Theorem~\ref{thm:rank} bounds
$h(W)=\log_q|C|$ by $(4^k+2^k)/2$.

Now fix a possible broadcast value $\ell$. Each receiver uses the
same value $\ell$ on all inputs in $L^{-1}(\ell)$, so that fiber is
a storage code. Summing the size bound over all fibers gives
\[
 q^{4^k}\le |\operatorname{im} L|\,q^{(4^k+2^k)/2}.
\]
This proves the claimed lower bound, even for nonlinear encoders.

\medskip
\noindent\field{The matching binary scheme}
Use the original coordinates and let $A$ be the adjacency matrix.
Over $\F$ take $M=I+A$. In $\ker M$, each bit is the sum of its
neighbors' bits. For the broadcast, send the parities indexed by a
basis of the row space of $M$. Every receiver can form its own row
parity and subtract the known neighbors to recover its bit. Hence
rank $r_k$ gives a broadcast of $r_k$ bits and storage of $4^k-r_k$
bits. We include a derivation of the known rank \cite{BZ,BSY}.

\medskip
\noindent\field{Rank computation}
In the group algebra $\mathcal R_k=\F[\F^{2k}]$, let $g_i$ be the
basis element for translation by $e_i$. Multiplication by
$D_k=1+\sum_{i=1}^{2k}g_i+\prod_{i=1}^{2k}g_i$ represents $M$.
Since the generators commute and square to 1, $D_k^2=0$ in
characteristic two. For the recursion use $D_0=1+1=0$.

Set $D=D_{k-1}$, $p=\prod_{i=1}^{2k-2}g_i$, $x=1+g_{2k-1}$ and
$y=1+g_{2k}$. Over $\mathcal R_{k-1}$ the elements $1,x,y,xy$ form
a basis. Replacing $x,y$ by $X=x+1+p$, $Y=y+1+p$ is triangular with
unit diagonal. As $p^2=1$, we have $X^2=Y^2=0$ and
\[
 D_k=D+(1+p)(x+y)+pxy=D+pXY.
\]
On coefficients in $1,X,Y,XY$ the map is
$(a,b,c,d)\mapsto (Da,Db,Dc,Dd+pa)$. On the $(a,d)$ block the kernel
consists of arbitrary $d$ and $a=pDd$, since $D^2=0$. This block
therefore has rank $4^{k-1}$. Each remaining block has rank $r_{k-1}$.
Consequently
\[
 r_0=0,\qquad r_k=4^{k-1}+2r_{k-1}
 \qquad\Longrightarrow\qquad r_k=(4^k-2^k)/2 .
\]
This attains both bounds. Applying the same binary scheme separately
to each bit of a block gives equality for $q=2^m$, $m\ge1$.
\end{proof}

\newpage
\linespread{1.0}\selectfont
\section{Comparison and verification}\label{sec:context}
The folded 3-cube is $K_4$. For the folded 5-cube, also called the
Clebsch graph, Cameron, Dang and Riis \cite{CDR} gave bounds of 10 and
11 on its guessing number. Two subsequent repository manuscripts
\cite{H4,Oli5} prove the exact value 10. For the larger graphs, a
uniform bound in \cite{Oli} is
\[
 h(W)\le \tfrac12\left(4^k+\tbinom{2s}{s}\tbinom{2t}{t}\right),
 \qquad s=\lfloor k/2\rfloor,\quad t=k-s .
\]
Choosing one element from each of $r$ disjoint pairs gives $2^r$ of
the $\binom{2r}{r}$ subsets of size $r$. There are more such subsets
for $r\ge2$. Theorem~\ref{thm:rank} thus improves this particular
bound for every $k\ge3$.
\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}crrrr@{}}
\toprule
Graph & Vertices & Upper bound \cite{Oli} & Exact storage & Min.\ broadcast\\
\midrule
$F_3$ & 4 & 3 & 3 & 1\\
$F_5$ & 16 & 10 & 10 & 6\\
$F_7$ & 64 & 38 & 36 & 28\\
$F_9$ & 256 & 146 & 136 & 120\\
$F_{11}$ & 1,024 & 572 & 528 & 496\\
$F_{13}$ & 4,096 & 2,248 & 2,080 & 2,016\\
\bottomrule
\end{tabular}\\[4pt]
\emph{All coding quantities are in bits for a binary alphabet.}
\end{center}

\noindent\field{Verification and materials}
The accompanying Lean 4.19.0 proofs establish Theorem~\ref{thm:rank}
in the one-agreement coordinates and both bounds in
Theorem~\ref{thm:main}. The coordinate change, Corollary~\ref{cor:unequal}
and the matching binary construction, including its rank, have written
proofs. The Python script checks the relabeling, ranks and decoding
identities for the six rows above. The study README gives build
instructions and links each result to the relevant files.

\noindent\field{Status}
This research draft has not been peer reviewed. The literature search
found no earlier matching general upper bound. Priority remains open.

\end{document}